\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\title{Sharp rounding-robust bounds for common reference blends of published regional rainfall means}
\author{Zackary Loevseth}
\date{December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
This note studies a deterministic reconciliation question for the regional seasonal mean day-1 precipitation rates printed in Table~3 of Sunil et al. (arXiv:2612.10419v1). In each of two periods, can one convex combination of three reference products agree with the four reported WeatherEx Forecasting System (WFS) means to within 20\% relative to the blend? We prove that neither period admits such a combination, even under the most favorable simultaneous perturbations of every printed value by $\pm0.005$ mm/day. Exact minimax tolerances at the printed centers are approximately 36.6895\% (March--May) and 36.8640\% (July plus September); favorable and adverse rounding endpoints are certified analytically. The worst refitted tolerances equal the fixed-weight robust tolerances, 37.5123\% and 36.9870\%, respectively. The two failures have different causes: competing regional constraints in March--May, and a single reference-range obstruction in July plus September. This calculation concerns printed aggregates and a specified rounding box; it neither reconstructs the underlying fields nor tests forecast skill.
\end{abstract}

\section{Question and data}
Sunil et al.\ \cite{sunil} evaluate WFS v1 against reference rainfall products over India. Their Section 3.9 discusses sensitivity to the reference product and temporal accumulation window. The present calculation is a derived question, not an optimization posed by those authors. We take their versioned Table~3 (PDF p.~10) as given and ask how far a \emph{common} reference mixture can reconcile the four regional WFS means within each of two periods.

The selected quantities in Table~\ref{tab:data} are seasonal mean day-1 precipitation rates in mm/day over IMD-covered land cells. The published MAM window spans March--May 2026 (92 days); the published label JJAS refers in this table only to July and September 2026 (61 days). The Domain entries lack CPC and are excluded. No other season, aggregation, or field is substituted. The references are IMD, CPC and CMORPH2, in that order. Multiplying all entries of a row, including its rounding interval, by its common number of days leaves the relative calculation unchanged.

\begin{table}[htbp]
\centering
\caption{Selected printed entries of Table 3 of \cite{sunil}, in mm/day.}
\label{tab:data}
\begin{tabular}{llrrrr}
\toprule
Period & Region & IMD & CPC & CMORPH2 & WFS\\
\midrule
MAM & India (land) & 1.46 & 1.62 & 2.51 & 1.90\\
& Western Ghats & 1.05 & 1.27 & 2.26 & 2.05\\
& Central India & 0.60 & 0.75 & 1.67 & 0.61\\
& NE India & 6.66 & 6.31 & 7.73 & 8.43\\
\midrule
Jul + Sep & India (land) & 7.31 & 7.41 & 6.25 & 8.26\\
& Western Ghats & 7.19 & 7.00 & 5.46 & 8.50\\
& Central India & 8.72 & 8.93 & 7.22 & 10.04\\
& NE India & 9.63 & 9.15 & 8.29 & 13.18\\
\bottomrule
\end{tabular}
\end{table}

Let $a_j$ denote a row's three printed reference rates and $W$ its WFS rate. The weights $w=(i,p,x)$ are nonnegative with $i+p+x=1$; its printed blend is $B=\sum_j a_jw_j$. The relative error is $|W/B-1|$, with the blend in the denominator. One weight vector is used for all four rows in a period; each period may use its own vector. This convention defines the question and is not a claim that an observed physical field is a blend. Let $d=0.005$ mm/day. Each cell, including WFS, is allowed to vary independently in its closed interval of radius $d$, modeling decimal rounding only. All reference denominators remain positive.

\section{Exact interval constraints}
For fixed $w$, the ratio attainable under rounding is the entire interval $[(W-d)/(B+d),(W+d)/(B-d)]$. Both endpoints are attained by shifting all three references together, and continuity gives the intervening values. For $0\le t<1$, the following pair of inequalities describes three distinct feasibility questions, indexed by $s\in\{-1,0,+1\}$:
\begin{equation}
 W+sd\le(1+t)(B-sd),\qquad W-sd\ge(1-t)(B+sd).
 \label{eq:interval}
\end{equation}
Here $s=-1$ permits favorable data in the box, $s=0$ uses the printed centers, and $s=+1$ enforces every possible realization with the same weights. The rowwise favorable choices can be attained simultaneously by independence of the stipulated intervals. At a fixed $t$, both constraints are linear in the weights, so ordinary convex feasibility and bisection apply (see \cite[Sections 4.2.5, 4.3.2]{boyd}).

\section{Why 20\% fails in both periods}
Write $C,G,N$ for the printed MAM Central India, Western Ghats and NE India blends, respectively. Even with favorable rounding and $t=1/5$, equation~\eqref{eq:interval} requires
\[
 C\le0.77375,\qquad
 G\ge2039/1200,\qquad N\ge8419/1200.
\]
The column differences imply $G-C\le0.59$ and $N-C\le6.06$. Thus $G\le1.36375$ and $N\le6.83375$, each contradicting its lower bound independently. These are the only minimal infeasible subsets: pure CPC works for India (land) and Central India, while $(1/3,0,2/3)$ works for India (land), Western Ghats and NE India, even for $s=+1$. Every subset avoiding both conflicting pairs lies in one of those two feasible sets. In particular, all four regions are separately feasible at 20\%.

For July plus September, the most favorable attainable NE India ratio is at least $13.175/9.635=1+708/1927>1.2$. The other three regions are simultaneously feasible under adverse rounding with pure IMD. Therefore NE India alone is the unique minimal infeasible subset. Regional weights could resolve the March--May conflicts but cannot resolve this single-row obstruction.

\section{Sharp MAM tolerances}
In this section write values in units of $d$ (so the rounding radius is one).
The three printed reference column values of $92G-99C$ are $7440,8518,8518$. Thus $92G-99C=8518-1078i$ for any mixture. The constraints require
\[
 G\ge\frac{410+s}{1+t}+s,\qquad
 C\le\frac{122-s}{1-t}-s.
\]
Rearranging gives the necessary inequality
\begin{align}
 P_s(t)={}&(8518-191s)(1-t^2)\\
 &-92(410+s)(1-t)+99(122-s)(1+t)\nonumber\\
 \ge{}&1078i(1-t^2)\ge0.\nonumber
\end{align}
For each $s$, $P_s$ increases strictly on $[0,1]$, since
$P'_s(t)=49798-7s-2(8518-191s)t>0$.
It has a unique zero $T_s$ in $(0,1)$. At this value, $i=0$, and both binding inequalities must be equalities. Set
\[
 x_s=\frac{(410+s)/(1+T_s)+s-254}{198},\qquad
 w_s=(0,1-x_s,x_s).
\]
Equivalently, $x_s$ is the positive root of $72864x^2+D_sx+E_s=0$, with
\begin{center}
\begin{tabular}{rrrr}
\toprule
$s$ & $D_s$ & $E_s$ & $x_s$ (approx.)\\
\midrule
$-1$ & 53234 & $-16316$ & 0.232503907432\\
$0$ & 53276 & $-16288$ & 0.232070456561\\
$+1$ & 53318 & $-16268$ & 0.231728978201\\
\bottomrule
\end{tabular}
\end{center}
The sharp tolerance is $(410+s)/(254-s+198x_s)-1$.

To check attainment, exact root brackets give $0.21<x_s<0.25$ and $T_s>0.30$. Throughout this weight interval, the signed errors on the CPC--CMORPH2 edge, over every permitted rounding, have the following bounds:
\begin{center}
\begin{tabular}{lrr}
\toprule
Region & Minimum & Maximum\\
\midrule
India (land) & $19/739$ & $1031/18019$\\
Western Ghats & $209/609$ & $5821/14729$\\
Central India & $-76/197$ & $-1616/4691$\\
NE India & $351/1334$ & $9159/33016$\\
\bottomrule
\end{tabular}
\end{center}
The other two regional constraints are strictly within $\pm0.30$; the opposite inequalities of the two binding rows are slack. Hence the necessary bound is attained by $w_s$, uniquely for these three optimization questions.

For $s=+1$ one admissible table simultaneously takes the Ghats forecast high and its three references low, and the Central India forecast low and its references high. This table imposes the bound $T_{+1}$ on every candidate weight, even after refitting. The fixed $w_{+1}$ attains the bound throughout the box. Therefore the worst refitted optimum equals the fixed-weight guarantee. Reversing these shifts yields an admissible table attaining the favorable lower bound for $s=-1$.

\subsection{Uniqueness under refitting}
For any realized table the reference pairs $(C_j,G_j)$ form three points. The CPC-to-CMORPH2 line has positive slope and strictly supports their convex hull above IMD. The consecutive-difference determinant in scaled units is at least
\[
 (44-2)(184-2)-(30+2)(198+2)=1244>0.
\]
On this edge, with CMORPH2 weight $x$, the sum $W_G/G(x)+W_C/C(x)-2$ decreases strictly. At $x=0.21$ its minimum over the allowed box is $109327/6391299>0$; at $x=0.25$ its maximum is $-83/7865<0$. At the unique zero, the opposite signed errors have equal magnitudes, exceed $0.30$, and the remaining two regions are slack, by the bounds above. At that optimum an equally good or better blend must have $G$ at least the crossing-point $G$ and $C$ at most the crossing-point $C$. Strict support and positive slope force equality and therefore the unique edge solution. The refitted CMORPH2 weight varies from about 0.2212076033 to 0.2429298999. These endpoints occur with both WFS values low and both reference rows high, and the reverse, respectively, by monotonicity of the root equation; they are not the configurations extremizing the tolerance.

\section{Sharp July plus September and joint tolerances}
For NE India, IMD strictly exceeds both other references throughout the rounding box, and the smallest WFS is greater than the largest reference. Pure IMD is the unique best mixture for this row, keeping all other errors below 20\% throughout the box. The exact tolerances for $s=-1,0,+1$ are
\[
 \frac{2636+s}{1926-s}-1
 \in\left\{\frac{708}{1927},\frac{355}{963},\frac{712}{1925}\right\}.
\]
An adverse realization attains the last bound even after refitting, while pure IMD meets it for all realizations. As the two periods use separate weight vectors, the joint required tolerance is the larger of the two period optima. Independent boxes allow simultaneous endpoint realizations. The refitted optimum varies continuously on the connected box: the objective is uniformly continuous on the compact joint domain of weights and allowed data, and minimizing over the compact simplex preserves continuity. Thus the possible values fill the interval between the favorable and adverse bounds, both separately and jointly.

\begin{table}[htbp]
\centering
\caption{Sharp minimax tolerances, as percentages (rounded for display). The last two columns coincide but correspond to distinct questions.}
\label{tab:bounds}
\small
\begin{tabular}{lrrrr}
\toprule
Period & Favorable & Printed & Worst refit & Fixed robust\\
\midrule
MAM &35.864251285&36.689470845&37.512307748&37.512307748\\
Jul + Sep &36.741048262&36.863966771&36.987012987&36.987012987\\
Both &36.741048262&36.863966771&37.512307748&37.512307748\\
\bottomrule
\end{tabular}
\end{table}
Each exact tolerance is attained; smaller tolerances are infeasible. The displayed decimals are rounded. The binding period is July plus September at the printed centers, but MAM at the adverse endpoint. The infeasibility at 20\% is uniform under the stipulated rounding model.

\section{Verification and limitations}
The frozen analysis independently extracted the 32 selected entries from the versioned article's PDF and author-source TeX. Its exact weight-triangle clipping method enumerated minimal conflicts; rational bisection isolated six thresholds in intervals of width $(4/5)2^{-64}$. A second implementation checked the supporting-edge equations and 256 endpoint configurations of the eight binding MAM values. The archived independent model-based audit matched the two representations and all 32 selected entries; it used fresh exact Fourier--Motzkin elimination to check 90 nonempty subsets across rounding cases and isolate all six thresholds by 112 bisection steps. Every new enclosure lies within the original one. A separate checker verified all 102 feasible or infeasible certificates by substitution and integer arithmetic. This provides exact arithmetic checks, not human peer review. A fresh execution of the standalone exact certificate reader reproduced the pass for 90 subset and 12 threshold endpoint certificates. The original archive retains the failed first pure-IMD trial for India (land) plus Central India and the corrected CPC witness; the selected regions and threshold were unchanged.

The PDF and TeX are two representations of one article, not independent physical observations. The cited analysis release \cite{deposit} was identified through DataCite metadata; direct retrieval failed (HTTP 403 in the archived acquisition). No release scripts, raw grids, masks, forecast fields, station records or hidden decimals were inspected or recomputed. Differences in reference product grids, precipitation windows and processing described by Sunil et al.\ are inherited as printed; the reported WFS and IMD windows overlap by 21 hours. No temporal realignment or processing correction is performed.

The $\pm0.005$ box is a stipulated deterministic rounding model, not a sampling confidence interval. Data interdependence from spatial overlap might narrow the attainable range, but restrictions within the box cannot remove the 20\% contradiction. A different denominator, aggregation, reference set or period would define a different optimization problem. The calculation says nothing about storm prediction, station errors, event skill, causation, calibration, operational warnings or observational truth. Neither blending rainfall products nor convex feasibility is claimed as new. The source's observations of reference sensitivity and the NE India excess are prior work; the contribution here is the specified common-weight minimax calculation, minimal conflicts and rounding certificates for this table. Priority remains unestablished.

\paragraph{Data and computational evidence.}
The accompanying ancillary files contain the 32 transcribed entries from the cited versioned Table~3, the exact certificate records and a standalone Python standard-library certificate reader. The source PDF used in the archived source check has SHA-256 \texttt{8b855e19c836cdf53cfa5bc335bd066a54bbd2e9e305823980d9e5d676e13d1f}. Running \texttt{python3 anc/check.py} verifies the 90 subset and 12 threshold endpoint certificates by exact arithmetic; it does not rerun the original optimization or reconstruct forecast or observation fields. This supplement contains neither the raw fields nor a copy of the third-party article.

\paragraph{Partial formal verification.}
A separate Lean 4 companion contains 29 kernel-checked statements covering the scaled printed table's interval feasibility reduction, the conflicting regional pairs and their complementary feasible witnesses, the MAM algebraic minimum and unique optimal blend for each of the three rounding modes, the July plus September rational optima, and the adverse-refit lower bounds. It checks the archived rational brackets of the three MAM optima. The arbitrary-realization MAM refit geometry and full weight range, continuity and joint-period range argument, source-table extraction, and full certificate replay are not formalized. No claim of full formalization, proof-assistant registry verification, or validation of underlying forecasts is made.

\paragraph{AI assistance.}
AI systems assisted research, mathematical derivation, code implementation, computational verification, independent model-based audit, partial Lean formalization, and manuscript drafting. The independent checks are model-assisted mathematical and computational checks, not human peer review.

\end{document}